\documentclass[11pt,letterpaper,abstract=true]{scrartcl}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage[UKenglish]{babel}
\usepackage{mathtools}
\usepackage{amssymb,amsthm}
\usepackage{booktabs}
\usepackage{xcolor}
\usepackage{etoolbox}
\usepackage{enumitem,needspace}
\usepackage{tikz}
\usepackage{xurl}
\usepackage[hidelinks,unicode]{hyperref}
\usepackage[capitalise,noabbrev]{cleveref}
\hypersetup{
  colorlinks=true,
  linkcolor=blue!40!black,
  citecolor=blue!40!black,
  urlcolor=blue!40!black,
  pdftitle={The Approximation Threshold for Moldable Precedence Scheduling},
  pdfauthor={Klaus Jansen and Felix Ohnesorge},
  pdfsubject={Moldable scheduling, precedence constraints, approximation algorithms},
  pdfkeywords={moldable scheduling, linear programming, dynamic programming, hardness of approximation}
}
\numberwithin{equation}{section}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\setkomafont{disposition}{\normalfont\bfseries}
\setkomafont{title}{\normalfont\LARGE\bfseries}
\newcommand{\OPT}{\operatorname{OPT}}
\newcommand{\Cmax}{C_{\max}}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\htp}{\operatorname{ht}}
\newcommand{\Pred}{\operatorname{Pred}}
\newcommand{\Succ}{\operatorname{Succ}}
\newcommand{\E}{\mathbb E}
\newcommand{\KL}{\operatorname{D}}
\newcommand{\yes}{\textnormal{\textsc{Yes}}}
\newcommand{\no}{\textnormal{\textsc{No}}}
\newcommand{\ind}{\mathbf 1}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\definecolor{deepblue}{RGB}{30,69,106}
\definecolor{deepteal}{RGB}{12,108,98}
\title{The Approximation Threshold for\\ Moldable Precedence Scheduling}

\author{%
    Klaus Jansen\thanks{Kiel University, kj@informatik.uni-kiel.de, \url{https://orcid.org/0000-0001-8358-6796}}
    \and
    Felix Ohnesorge\thanks{Kiel University, foh@informatik.uni-kiel.de, \url{https://orcid.org/0009-0003-8023-3380}}
}

\date{}
\AfterEndEnvironment{abstract}{%
  \par\smallskip
  {\small\noindent\textbf{Keywords.} Moldable scheduling, precedence constraints, approximation algorithms, inapproximability.
  \par
  \small\noindent\textbf{Funding.} Deutsche Forschungsgemeinschaft (DFG, German Research Foundation), project 453769249.}%
}
\begin{document}
\maketitle

\begin{abstract}
      In moldable job scheduling, we are given $n$ jobs and $m$ identical
      processors. For each job we choose a number of processors that
      remains fixed throughout its execution. We consider
      the problem of minimising the makespan subject to arbitrary precedence
      constraints. We assume that the processing time of a job is
      nonincreasing and its work is nondecreasing in the number of
      processors assigned to it.

      For every fixed $\varepsilon>0$, we present a deterministic
      polynomial-time $(2+\varepsilon)$-approximation algorithm. For a
      fixed number of processors, we obtain an approximation ratio of
      $2-1/m+\varepsilon$. Our dynamic program recursively divides a
      partial schedule into time intervals. By postponing the assignment
      of some jobs until a final list scheduling step, we can describe
      each interval by a bounded number of jobs. For a large number of
      processors, we use a linear program to find a time window for each
      job and choose a nonpreemptive execution within this window.

      We further show that it is NP-hard to approximate the makespan
      within $2-\varepsilon$ for any fixed $0<\varepsilon<1$, even
      for identical jobs following Amdahl's law with serial fraction
      $1/2$ and precedence graphs of height bounded in terms of $\varepsilon$.
      Thus, unless $\mathrm{P}=\mathrm{NP}$, the infimum approximation
      ratio achievable in polynomial time is two.
\end{abstract}

\section{Introduction}\label{sec:intro}

In the classical problem of scheduling jobs with precedence constraints
on identical processors, each job occupies a single processor for a given
amount of time. In many applications, we can speed up the execution of
a job by assigning several processors to it. We call such a job
\emph{moldable} if we can choose the number of processors before starting
the job and have to keep this number fixed during its execution.

To see how the precedence constraints affect this choice, consider four
jobs and four processors. The first job has a processing time of $2+2/p$
on $p$ processors, whereas each of the other three jobs takes three time
units, independently of the number of processors assigned to it.
If all jobs are independent, we can assign one processor to each job
and finish after four time units. Assigning all four processors to the
first job reduces its processing time to $5/2$. However, we now have to
wait for this job to finish before starting the other three jobs, giving
a makespan of $11/2$. If the first job has to finish before any of the
other jobs can start, precisely this assignment is optimal.

\begin{definition}[Moldable scheduling with precedence constraints]\label{def:model}
      We are given a set $J$ of $n$ jobs, a directed acyclic graph
      $G=(J,E)$ and $m$ identical processors. For each job $j\in J$ and
      each $p\in[m]=\{1,\ldots,m\}$, the processing time $t_j(p)$ is
      given explicitly as a positive rational number.

      A schedule assigns to each job $j$ a start time $s_j\ge0$ and a set
      of $p_j$ processors, where $p_j\in[m]$. Job $j$ occupies this set
      throughout $[s_j,f_j)$, where $f_j=s_j+t_j(p_j)$. A schedule is
      feasible if no processor executes two jobs at the same time and
      $f_i\le s_j$ for every $(i,j)\in E$. Our objective is to minimise
      the makespan $\Cmax=\max_{j\in J}f_j$.
\end{definition}

We denote the optimum makespan by $\OPT$ and assume that $n\ge1$.
As the processors are identical and their indices need not be consecutive,
it suffices to specify $s_j$ and $p_j$ for each job and to check that
at most $m$ processors are used at any point in time. Indeed,
considering the jobs in order of their start times, we can assign any
$p_j$ free processors to job $j$ and keep them until $f_j$.

The \emph{work} of a job $j$ on $p$ processors is given by $p\,t_j(p)$.
Throughout this paper we consider \emph{monotone} moldable jobs, i.e.,
for every $j\in J$ and $1\le p<m$ we have
\begin{equation}\label{eq:monotone}
      t_j(p+1)\le t_j(p),\qquad
      p\,t_j(p)\le(p+1)t_j(p+1).
\end{equation}
In particular, reducing the number of processors assigned to a job
from $p$ to $r\le p$ increases its processing time by a factor of at
most $p/r$. We will use this observation to free processors for other
jobs while bounding the increase in the makespan.

\subsection{Related Work}\label{sec:related}

Several earlier papers refer to the problem considered here as
\emph{nonpreemptive malleable} job scheduling~\cite{JZ12}.
Turek, Wolf and Yu~\cite{TWY92} separated the allocation of processors
from the scheduling of the resulting parallel tasks for independent jobs.
With precedences, the allocation step must also control the duration of
every path. Lep\`ere, Trystram and Woeginger~\cite{LTW02} obtained a
$(3+\sqrt5)$-approximation for general precedence graphs under
\eqref{eq:monotone}. Jansen and Zhang~\cite{JZ06} refined the linear
program and the analysis of rounding and list scheduling, obtaining a
factor of $4.730598\ldots$. Chen~\cite{Che18} proposed an iterative
linear programming method. He reports a factor of $4.4841$ after two
iterations and bounds tending to $2+\sqrt2$ as the number of iterations
increases. The limiting value need not be attained at any fixed iteration.

Better approximation ratios are known under additional assumptions on
the processing times. The \emph{speedup} of job $j$ on $p$ processors
is $t_j(1)/t_j(p)$. For linear speedup up to a job-specific limit,
Wang and Cheng~\cite{WC92} proved a
$3-2/m$ bound for the earliest completion time rule. Jansen and
Zhang~\cite{JZ12} gave a $3.291919\ldots$-approximation for concave
speedup and showed that concavity implies convexity of work as a function
of duration. In the convex-work model, one keeps the smallest allocation for
each distinct duration and requires the piecewise-linear interpolation
through the remaining duration--work points to be convex. Chen and
Chu~\cite{CC13} obtained a $(2+\sqrt2)$-approximation for this model.
Chen~\cite{Che26a} identified an invalid elimination step in their
additional claim of $2.9549$ for strictly decreasing processing times.

Taking the speedup into account when rounding the fractional processing
times, Chen~\cite{Che26a} obtained approximation ratios of
$3.016208\ldots$ for convex work and $2.973912\ldots$ for concave
speedup. A subsequent paper~\cite[p.~2]{Che26b} reports improved
values of $3.0035$ and $2.9346$, respectively. Jansen and
Ohnesorge~\cite{JO26} combined different rounding thresholds and
processor caps and obtained $2.802671$ for convex work.

It is worth noting that monotonicity alone does not imply convexity of
work. Consider, for example, a job with processing times $(1,1,2/3,8/15)$
and corresponding work
$(1,2,2,32/15)$. After discarding the second allocation, the work at
duration $2/3$ is $2$, whereas the chord through the endpoints gives
$38/21$.

One can also restrict the precedence graph. For independent monotone
moldable jobs, Jansen and Land~\cite{JL18}
give a polynomial-time approximation scheme, including for compact
input encodings. For precedence orders of bounded width,
G\"unther, K\"onig and Megow~\cite{GKM14} give a fully polynomial-time
approximation scheme for the nonpreemptive scheduling problem.
The width is the maximum number of pairwise incomparable jobs.
Even for two processors, this number can be as large as $n$.

In the preemptive malleable model a job's allocation can change while
it runs. Makarychev and Panigrahi~\cite{MP14} obtained a
$(2+\varepsilon)$-approximation for concave processing functions in
that model. We must realise each job by a single interval at one
integer allocation. In online scheduling, the scheduler may learn
about a task only when its predecessors finish. Perotin and
Sun~\cite{PS24} study competitive guarantees for common speedup
models. For general monotone jobs, Perotin, Verrecchia and
Raghavan~\cite{PVR26} prove matching $O(\sqrt m)$ and $\Omega(\sqrt m)$
competitive bounds up to constants. Our algorithms are offline and use
the whole input graph.

Interpreting the work of a job as its cost relates our problem to the
discrete time--cost tradeoff problem~\cite{Sku98}. In both problems we
choose processing times subject to bounds on the longest path and the
total cost. In our setting we additionally have to ensure that enough
processors are available whenever we start a job. A different restriction
occurs in resource scheduling, where every job has a prescribed
resource requirement throughout its execution. The hardness result
of Das and Sun~\cite{DS25} for that setting does not transfer directly.
Here a job using $p$ processors for time $t$ can always run on
$r\le p$ processors in time at most $pt/r$.

Of particular interest to us is the special case in which the
processing time of every job is independent of the number of processors.
We can then assign one processor to each job and obtain the classical
problem $P\mid\mathrm{prec}\mid\Cmax$.
Graham's list scheduling bound is $2-1/m$~\cite{Gra66}. For unit jobs
on a fixed number of machines, Levey and Rothvoss~\cite{LR16},
Garg~\cite{Gar18} and Li~\cite{Li21} developed increasingly efficient
approximation schemes using recursive decompositions. Exact polynomial
algorithms were subsequently given for three machines~\cite{OAI26s}
and for any fixed number of machines~\cite{Jan26a,Jan26b}. A common
idea is to describe a time interval by a bounded number of jobs.
Here durations can differ by arbitrary factors and the allocations
are unknown. We obtain a small description by temporarily removing
jobs and accounting for the longest chain removed at each cut.

For variable $m$, Lenstra and Rinnooy Kan~\cite{LRK78} established
hardness of approximation below $4/3$ for unit jobs.
Svensson~\cite{Sve11} obtained hardness below two under the
Bansal--Khot variant of the Unique Games Conjecture~\cite{BK09}.
Bazzi and Norouzi-Fard~\cite[Hypothesis~5 and Section~4.2]{BN15}
introduced a multilayer graph hypothesis and derived the same threshold
even with preemption.

\subsection{Our Contributions}

Graham's analysis suggests a natural goal for moldable scheduling.
For any choice of allocations, let $W$ be the total work and let $L$
be the maximum sum of processing times along a path. Both $W/m$ and
$L$ are lower bounds on the makespan for these allocations. For jobs
requiring one processor, list scheduling yields a makespan of at most
$W/m+(1-1/m)L$. The proof uses the fact that whenever a ready job has
to wait, all processors are busy. For moldable jobs, even a single
busy processor may prevent a ready job from starting if this job
requires all $m$ processors. Moreover, changing the allocation to start
the job earlier may increase $L$.

We show that we can nevertheless obtain an approximation ratio
arbitrarily close to two under the sole assumption of monotonicity.

\begin{theorem}\label{thm:main}
      For every fixed $\varepsilon>0$, there is a deterministic polynomial-time
      $(2+\varepsilon)$-approximation algorithm for monotone moldable job
      scheduling with arbitrary precedence constraints, even when $m$ is
      part of the input.
\end{theorem}

We distinguish two cases depending on the number of processors. In
\cref{sec:fixed} we first consider a bounded number of processors.
Suppose that we knew the start times and allocations of some of the
jobs in an optimum schedule. We could then try to add the remaining
jobs by list scheduling, assigning a single processor to each of them.
By work monotonicity, the total work does not increase.
However, scheduling a long chain of the remaining jobs on one processor
may increase the makespan considerably. We show how to select the jobs
to be added such that we can bound this increase and find the partial
schedule by dynamic programming. For this case we obtain the following
stronger result.

\begin{theorem}\label{thm:fixed}
      For $0<\delta\le1$ there is a deterministic algorithm returning a schedule
      of length at most $(2-1/m+\delta)\OPT$ in time
      \[
            (nm/\delta)^{O(m/\delta)}\,\operatorname{poly}(|I|),
      \]
      where $|I|$ is the binary input length, including the rational
      accuracy parameter $\delta$.
\end{theorem}

For example, setting $\delta=1/(2m)$ gives a polynomial-time
$(2-1/(2m))$-approximation for every fixed $m$. The dependence on $m$
in the exponent prevents us from applying this algorithm in polynomial
time to arbitrary instances. In \cref{sec:many} we therefore present a
second algorithm for instances with sufficiently many processors. We
use a linear program to find fractional allocations with $W/m,L\le\OPT$.
For each job we then choose an integer allocation and a set of possible
start times in a time window. We show how to select one start time per
job such that the jobs we cannot start as planned can be scheduled on
a single reserved processor in at most $\varepsilon\OPT$ additional
time. The threshold on the number of processors depends only on
$\varepsilon$, which allows us to combine the two algorithms.

In view of \cref{thm:fixed}, one might hope to also obtain an
approximation ratio strictly below two when $m$ is part of the input.
We show that this is NP-hard even if all jobs have the same processing
time function and the height of the precedence graph, i.e., the maximum
number of jobs in a chain, is bounded.

\begin{theorem}\label{thm:hard}
      For every fixed $0<\varepsilon<1$, it is NP-hard to approximate the
      makespan within $2-\varepsilon$, even if every job has processing time
      \[
            t_j(p)=\frac{1+1/p}{2}
      \]
      and the height of the precedence graph is bounded by a constant
      depending only on $\varepsilon$.
\end{theorem}

This processing time function is given by Amdahl's law~\cite{Amd67}
with serial fraction $1/2$. The work $(p+1)/2$ is strictly increasing
in $p$, the speedup $2p/(p+1)$ is strictly concave and the processing
time--work pairs lie on the strictly convex curve $w(t)=t/(2t-1)$.
Thus, the hardness result also applies to the models with concave
speedup and convex work considered in earlier papers.

In \cref{sec:lower} we adapt the reduction of Bazzi and
Norouzi-Fard~\cite{BN15} to moldable jobs. We prove the property of
layered graphs needed for the reduction using a result of
Bonnet~\cite{Bon26} which builds on the hardness of Uniform Sparsest
Cut shown by OpenAI~\cite{OAI26c}. In particular, we do not require a
Unique Games assumption. The same proof gives NP-hardness of
approximation within $2-\varepsilon$ for ordinary unit jobs, even with
preemption (\cref{cor:unit}).

\section{Scheduling on a Bounded Number of Processors}\label{sec:fixed}

Consider an optimum schedule and cut it at some point in time $c$ at
which no job starts or finishes. At most $m$ jobs are executed at $c$.
Hence, for a fixed number of processors, we can easily enumerate all
possibilities for the set of these jobs. If we also knew which jobs
finish before $c$ and which jobs start after $c$, we could consider
the two resulting time intervals separately. Unfortunately, even if
no job is executed at $c$, there may be exponentially many ways to
partition the jobs between these two intervals.

Our idea is to remove some jobs from either side of the cut and to
remember only that we want to add them at time $c$. This gives us more
freedom in choosing the partition. In particular, we will show that we
can describe the jobs remaining on either side by a bounded number of
jobs. We first analyse how much the makespan increases when adding the
removed jobs. This will tell us which jobs we can afford to remove.

We write $i\prec j$ if there is a directed path from $i$ to $j$ in $G$.
Whenever we consider a subset of the jobs, we restrict this order to
the subset. In particular, removing a job on a path from $i$ to $j$
preserves the precedence $i\prec j$. As we will execute each removed
job on a single processor, we define
\[
      u_j=t_j(1),\qquad \wt(S)=\sum_{j\in S}u_j,\qquad
      \htp(S)=\max\{\wt(C):C\subseteq S\text{ is a chain}\},
\]
where $\htp(\varnothing)=0$. Thus, $\wt(S)$ is the minimum work required
to execute the jobs in $S$ and $\htp(S)$ is the length of a longest
chain in $S$ if each job is assigned one processor. We can compute the
latter by a longest path computation in the transitive closure of $G$
restricted to $S$. By work monotonicity and by scheduling all jobs
consecutively in topological order, respectively, we obtain
\begin{equation}\label{eq:work}
      \wt(J)/m\le\OPT\le\wt(J).
\end{equation}

For a removed job, we keep its position relative to its predecessors
and successors by temporarily setting its processing time to zero.
We call the resulting assignment a \emph{timetable}.

\begin{definition}[Timetable]\label{def:tt}
      A timetable of horizon $H$ assigns each job either a \emph{retained
      execution} $[s_j,f_j)$ at allocation $p_j\in[m]$ with
      $f_j-s_j\ge t_j(p_j)$, or a \emph{label} $s_j=f_j$ requiring no
      processors. All endpoints are in $[0,H]$. Retained executions must
      satisfy the capacity constraint, and $f_i\le s_j$ must hold for
      every $i\prec j$, including labelled jobs.
\end{definition}

Let $R$ denote the set of retained jobs and let $O_a$ be the set of jobs
with label $a$. When we reach time $a$, we postpone starting any further
retained jobs until we have scheduled all jobs in $O_a$. Jobs already
running continue their execution, as illustrated in \cref{fig:insert}.
Whenever a processor becomes available, we use it to start a ready job
of $O_a$. Thus, we can apply Graham's list scheduling argument to each
set $O_a$ separately. To this end, we denote the total work and the sum
of the lengths of the resulting longest chains by
\begin{equation}\label{eq:WD}
      W=\sum_{j\in R}p_jt_j(p_j)+\sum_a\wt(O_a),
      \qquad D=\sum_a\htp(O_a),
\end{equation}
respectively, where the sums range over the distinct labels. For a
retained job we count only its actual work, even if we have reserved
a longer interval for it in the timetable.

\begin{lemma}[Insertion]\label{lem:insert}
      A timetable can be converted in polynomial time into a feasible
      schedule of makespan at most
      \begin{equation}\label{eq:insert}
            W/m+(1-1/m)(H+D).
      \end{equation}
\end{lemma}
\begin{proof}
      We first shorten each retained execution to its actual processing
      time, keeping its start time, and assign processors greedily in
      order of the start times. We call the times in this shortened
      timetable \emph{nominal times}. We now describe how to obtain
      the actual schedule by going through the nominal start times,
      completion times and labels in increasing order.

      At a nominal time $a$, we first account for the retained jobs
      finishing at $a$. We then pause the nominal clock and schedule
      the jobs in $O_a$ by list scheduling. More precisely, whenever a
      processor is free and a job $j\in O_a$ is ready, we start $j$ on
      this processor for $u_j$ time units. During this pause, retained
      jobs continue running and we may use their processors as soon as
      they finish. Once all jobs in $O_a$ have finished, we start the
      retained jobs with nominal start time $a$ on their assigned
      processors and resume the nominal clock.

      Between two events, we advance the nominal clock at unit speed
      as long as a retained job is running. If all running jobs have
      finished, we skip directly to the next event. Consequently, while
      a retained job is running, at least as much real time passes as
      nominal time. Thus, every retained job has finished by the time
      we reach its nominal completion time, and its processors are
      available for the next job assigned to them. For the same reason,
      all predecessors of jobs in $O_a$ outside $O_a$ have finished
      when the pause begins. The list schedule respects the precedences
      within $O_a$, and processing the events in the above order
      respects all remaining precedences.

      It remains to bound the makespan. Let $I$ be the total idle time
      summed over all processors. Since $m\Cmax=W+I$, it suffices to
      show that $I\le(m-1)(H+D)$. Outside the pauses, at least one
      processor is busy whenever real time passes. As the nominal clock
      advances by at most $H$, this accounts for at most $(m-1)H$
      units of idle time.

      Consider now the pause at label $a$. Starting with a job of $O_a$
      that finishes last, repeatedly choose a predecessor in $O_a$
      that finishes last among all such predecessors. This gives a
      chain $C$ of length at most $\htp(O_a)$. Before the first job
      of $C$ starts and between any two consecutive jobs of $C$, the
      next job of $C$ is ready. By list scheduling, all processors
      must be busy during these times, possibly executing retained
      jobs. Hence, idle time can only occur while a job of $C$ is
      running and amounts to at most $(m-1)\htp(O_a)$~\cite{Gra66}.
      Summing over all labels yields the desired bound.
\end{proof}

\begin{figure}[htbp]
      \centering
      \begin{tikzpicture}[x=0.76cm,y=0.56cm,font=\small]
            \tikzset{kept/.style={draw=deepblue,fill=deepblue!10},
                  added/.style={draw=deepteal,fill=deepteal!13}}
            \foreach \y/\name in {4.5/Nominal,0/Actual}{
                        \node[anchor=east] at (-.35,\y+1.5) {\name};
                        \foreach \i in {0,1,2,3} \draw[gray!45] (0,\y+\i)--(11.5,\y+\i);
                  }
            \foreach \y in {0,4.5}{
                        \draw[kept] (0,\y) rectangle (6,\y+1);
                        \node at (1.5,\y+.5) {$A$};
                        \draw[kept] (0,\y+1) rectangle (3,\y+3) node[midway] {$B$};
                  }
            \draw[kept] (3,5.5) rectangle (7,7.5) node[midway] {$C$};
            \draw[kept] (7,1) rectangle (11,3) node[midway] {$C$};
            \draw[added] (3,1) rectangle (5,2) node[midway] {$x$};
            \draw[added] (3,2) rectangle (6,3) node[midway] {$y$};
            \draw[added] (5,1) rectangle (7,2) node[midway] {$z$};
            \draw[dashed,deepteal] (3,4.3)--(3,8.05) node[above] {label $3$};
            \draw[dashed,deepteal] (3,-.2)--(3,3.55);
            \draw[dashed,deepteal] (7,-.2)--(7,3.55);
            \draw[<->,deepteal] (3,3.45)--node[above]{pause} (7,3.45);
            \foreach \x in {0,3,6,7,11} \node[below] at (\x,-.12) {$\x$};
      \end{tikzpicture}
      \caption{Insertion on three processors. The jobs $x,y,z$ have label
            $3$ and $x\prec z$. Job $A$ continues through the pause and finishes
            before the nominal clock resumes. Job $C$ starts when the inserted
            group is complete.}
      \label{fig:insert}
\end{figure}

In \cref{fig:insert}, the jobs $x,y,z$ require a total of $2+3+2=7$
units of work. As $x\prec z$ is the only precedence between these
jobs, their contribution to $D$ is $\max\{2+2,3\}=4$. Had we given
each of them a different label, their contribution would have been
seven. In general, giving each removed job its own label could result
in $D$ being as large as $\wt(J)$.

\subsection{Choosing the Jobs to Remove}\label{sec:cuts}

Suppose we obtain a timetable from an optimum schedule by keeping the
allocations of the retained jobs. Since the removed jobs are executed
on one processor each, we have $W\le m\OPT$. By \cref{lem:insert}, in
order to prove \cref{thm:fixed} it therefore suffices to achieve
\[
      H\le(1+\delta/2)\OPT
      \qquad\text{and}\qquad
      D\le(\delta/2)\OPT .
\]
Thus, we can spend half of the allowed increase of $\delta\OPT$ on
rounding the processing times and the other half on adding the removed
jobs.

Let $W_1=\wt(J)$ and $\tau=\delta W_1/(2mn)$. Rounding each processing
time up to a multiple of $\tau$ adds at most $n\tau$ to the length of
any chain. To see why this also suffices to bound the makespan,
consider an optimum schedule and add an arc between every
two consecutive jobs on each processor. As all arcs respect the order
of execution, the resulting graph is acyclic. Every path has length
at most $\OPT$ before rounding and gains at most $n\tau$ by rounding.
Starting each job as early as possible with respect to these arcs and
the rounded processing times preserves the order on each processor.
Hence, we obtain a schedule with all start and completion times on
the grid and makespan
\begin{equation}\label{eq:rounded}
      H\le\OPT+n\tau\le(1+\delta/2)\OPT ,
\end{equation}
where we used \eqref{eq:work}. We call this schedule the
\emph{comparison schedule}. We use the additional arcs only to show
its existence. In the following, all precedences refer to the original
graph and all weights $u_j$ to the original processing times.

Consider again a cut at time $c$. If we decide to keep a job on the
left of $c$, we also have to keep all its predecessors on the left.
Consequently, a set of jobs $F$ can specify a much larger set of jobs.
For $F\subseteq J$, let $\Pred(F)$ and $\Succ(F)$ denote the strict
predecessors and successors, respectively, of at least one job in $F$.
We write
\[
      {\downarrow F}=F\cup\Pred(F)
      \qquad\text{and}\qquad
      {\uparrow F}=F\cup\Succ(F).
\]
We call a set containing all predecessors of its jobs a \emph{down-set}
and define an \emph{up-set} analogously.

To describe the jobs on the left, we could choose $F$ to consist of
all maximal jobs on this side. However, if the jobs are independent,
we would have to include every one of them in $F$. In this case, we
could instead remove all of them at the cost of only the largest
one-processor processing time. The following lemma generalises this
observation. It allows us to keep at most $2K$ jobs in the description
and bounds the longest chain among the jobs we remove. We will choose
$K$ after bounding the sum of these chain lengths over all cuts.

\begin{lemma}\label{lem:peel}
      Let $K$ be a positive integer and $b>0$. Suppose at most $K$
      jobs in $S\subseteq J$ have $u_j>b$. There is an $F\subseteq S$
      of size at most $2K$ such that
      \begin{equation}\label{eq:peel}
            \htp(O)\le b+\wt(O)/K,\qquad O=S\setminus{\downarrow F}.
      \end{equation}
      The same statement holds for $O=S\setminus{\uparrow F}$.
\end{lemma}
\begin{proof}
      Imagine scheduling the jobs of $S$ in reverse precedence order
      on an unlimited number of processors, using one processor per
      job. We start each job as soon as all its successors in $S$
      have finished. For each $i\in S$, let $h_i$ be the greatest
      weight of a chain in $S$ starting at $i$. Then $h_i-u_i$ is the
      maximum of zero and the $h_j$ over all successors $j\in S$ of $i$.
      Thus, job $i$ runs in $[h_i-u_i,h_i)$. For $v\ge0$ let
      \[
            F(v)=\{i\in S:h_i-u_i\le v<h_i\}.
      \]
      The set $F(v)$ consists of the jobs running at time $v$.
      We claim that $S\cap{\downarrow F(v)}=\{i\in S:h_i>v\}$.
      One inclusion follows since $h$ decreases along the order.
      For the other, any $i$ with $h_i>v$ outside $F(v)$ has a successor
      with $h_j>v$. Following such successors terminates in $F(v)$.

      Take the first $d\ge0$ with $|F(d)|\le2K$ and put $F=F(d)$.
      Such a first point exists since the intervals are half-open and
      eventually none is active. The claim gives $O=\{i:h_i\le d\}$
      within $S$, so $\htp(O)\le d$. This suffices if $d\le b$.

      Otherwise, consider any time $v\in[0,d-b)$. By our choice of $d$,
      more than $2K$ jobs are running at $v$. At most $K$ of them have
      $u_i>b$, so at least $K$ finish by $v+b<d$ and belong to $O$.
      Counting the work of these jobs over the interval $[0,d-b)$ gives
      \[
            K(d-b)\le
            \int_0^{d-b}|\{i\in F(v):u_i\le b\}|\,dv
            \le\sum_{i\in O}u_i .
      \]
      This proves \eqref{eq:peel}. Reversing the order proves the
      second assertion.
\end{proof}

We now have to choose the cuts at which we apply \cref{lem:peel}.
The term $\wt(O)/K$ in \eqref{eq:peel} is easy to bound over all cuts,
since we remove each job at most once. The difficulty lies in bounding
the sum of the terms $b$. For instance, if we always cut the time
interval in half, the same large jobs may occur together in many
consecutive subproblems and force us to choose a large $b$ each time.

To avoid this, we consider the $2K$ jobs with largest $u_j$ in the
current subproblem. We want to choose $b$ as the smallest weight of
these jobs. For \cref{lem:peel} to apply on either side, it suffices to
leave at most $K$ of the selected jobs on each side. We achieve this
by cutting at a median of their start times. More precisely, we use
the point $a_j=s_j+\tau/2$ for job $j$. This point lies strictly
inside the rounded execution of $j$, and no job starts or finishes
there.

We start with the interval $[0,H]$ and all jobs at the root of a binary tree.
A node consists of an interval $[l,r]$ and a set $U$ of undecided jobs
executed entirely inside $[l,r]$ in the comparison schedule. If
$|U|<2K$, retain all these jobs at their comparison starts and allocations.
Otherwise we proceed as follows.

\begin{enumerate}[label=\textnormal{(\roman*)},leftmargin=*,itemsep=4pt]
      \item Select the $2K$ jobs in $U$ with largest $u_j$, breaking
            ties by index. Let $b_v$ be their minimum weight at this node $v$.
            Take $c$ to be the $(K+1)$st smallest point $a_j$ among the
            selected jobs. Thus $l<c<r$. Partition $U$ into
            \[
                  L=\{j\in U:f_j<c\},\quad R=\{j\in U:s_j>c\},\quad
                  X=\{j\in U:s_j<c<f_j\}.
            \]
            Retain $X$ at their comparison starts and allocations.

      \item Let $E_c$ consist of $X$ and the jobs retained at ancestor
            cuts whose executions also cross $c$. The sets
            \[
                  P=U\cap\Pred(E_c)\subseteq L,\qquad
                  Q=U\cap\Succ(E_c)\subseteq R
            \]
            must remain on their respective sides. A predecessor of a crossing
            job cannot be inserted at $c$ because that job has already started.
            The reverse argument applies to successors.

      \item At most $K$ selected jobs belong to either side, since their
            points lie strictly before or strictly after the median. Every job
            of $U$ heavier than $b_v$ is selected, so in particular
            each side has at most $K$ jobs heavier than $b_v$.
            We can therefore apply \cref{lem:peel} with $b=b_v$ to
            $L\setminus P$ and, with the order reversed, to $R\setminus Q$.
            Denote the resulting sets by $F^-$ and $F^+$, respectively.
            Recurse on $[l,c]$ and $[c,r]$ with
            \begin{equation}\label{eq:children}
                  U_L=P\cup(L\cap{\downarrow F^-}),\qquad
                  U_R=Q\cup(R\cap{\uparrow F^+}).
            \end{equation}
            Give all jobs of $O_c=(L\setminus U_L)\cup(R\setminus U_R)$
            the label $c$.
\end{enumerate}

At least the job defining the median belongs to $X$, so the recursion
terminates. Note that $U_L$ is a down-set in $U$ and $U_R$ is an up-set
in $U$. Moreover, the jobs given label $c$ are incomparable with all
jobs crossing $c$, since we excluded $P$ and $Q$ before applying
\cref{lem:peel}. We will use these properties to prove feasibility
when combining the solutions of the two subproblems.

\begin{lemma}\label{lem:charge}
      For the cuts of the comparison schedule we have
      \[
            \sum_{v\text{ internal}} b_v\le \wt(J)/K,
            \qquad D\le 3\wt(J)/K.
      \]
\end{lemma}
\begin{proof}
      We first count, for any fixed $z>0$, how often $b_v$ can be at
      least $z$. Call a job heavy if $u_j\ge z$. The internal nodes with
      $b_v\ge z$ are precisely the nodes containing at least $2K$ heavy
      jobs. They form a rooted subtree, possibly empty. Call them active.
      At an active node all selected jobs are heavy, and each child
      misses at least $K$ of the selected jobs, since it lies on one side
      of the cut. Child sets are subsets of the parent set, so the parent
      of an active node is active.

      We claim that if the subtree rooted at an active node contains
      $q$ active nodes, counting its root, its set $U$ contains at least
      $(q+1)K$ heavy jobs.
      We prove the claim by induction on $q$. If $q=1$, the node is
      active and hence contains at least $2K$ heavy jobs. If only one
      child is active, it contains at least $qK$ heavy jobs by induction
      and misses at least $K$ of the selected jobs. If both children are
      active and their subtrees contain $q_1$ and $q_2$ active nodes,
      their disjoint job sets together contain at least
      $(q_1+1)K+(q_2+1)K=(q+1)K$ heavy jobs.

      In particular, for any $z>0$ the number of active nodes is at
      most the number of heavy jobs divided by $K$. A node $v$ is
      active for an interval of thresholds of length $b_v$, and a job
      $j$ is heavy for an interval of length $u_j$. Integrating over
      all thresholds therefore gives
      \[
            \sum_v b_v
            =\int_0^\infty \#\{v:b_v\ge z\}\,dz
            \le\frac1K\int_0^\infty\#\{j:u_j\ge z\}\,dz
            =\frac{\wt(J)}K .
      \]

      It remains to bound $D$. Any chain in $O_c$ consists of a chain
      to the left of the cut followed by a chain to its right, either
      of which may be empty.
      The left part lies in $(L\setminus P)\setminus{\downarrow F^-}$, and
      symmetrically on the right. By \cref{lem:peel},
      \[
            \htp(O_c)\le 2b_v+\wt(O_c)/K .
      \]
      The forced jobs were excluded before applying the lemma, so only
      jobs actually labelled at $c$ occur in the last term. The cuts are
      distinct and the labelled sets are disjoint. Summing proves the
      second bound.
\end{proof}

Since $W_1=\wt(J)\le m\OPT$, \cref{lem:charge} now tells us how large
$K$ has to be. We set
\begin{equation}\label{eq:grid}
      K=\left\lceil\frac{6m}{\delta}\right\rceil,
      \qquad\text{giving}\qquad
      D\le\frac{3W_1}{K}\le\frac{\delta W_1}{2m}\le\frac{\delta}{2}\OPT .
\end{equation}
Thus, the cuts of the comparison schedule meet both of the desired
bounds. It remains to find a timetable with the same guarantee without
knowing an optimum schedule.

\subsection{Computing the Timetable}\label{sec:dp}

A straightforward dynamic program could store all the choices we made
on the path from the root to the current interval. Even though we store
only $O(K+m)$ jobs per cut, the number of cuts on this path need not be
bounded in terms of $m$ and $\delta$. We show that we can determine the
jobs in an interval $[l,r]$ from the information at $l$ and $r$ alone.

At each cut $c$ we store the crossing executions $E_c$ and the two
sets $F_c^-=F^-$ and $F_c^+=F^+$ of at most $2K$ job indices each.
For each crossing execution we record the job, its start and its
allocation, which also determine its rounded completion time.
Using the \emph{whole} input order, we define
\begin{equation}\label{eq:cones}
      B_c^-={\downarrow F_c^-}\cup\Pred(E_c),\qquad
      B_c^+={\uparrow F_c^+}\cup\Succ(E_c).
\end{equation}
Here we identify a set of execution records with the corresponding jobs.
Crossing jobs contribute only their strict predecessors or successors,
whereas $F_c^-$ and $F_c^+$ contribute themselves as well. In the
comparison schedule, every member of $B_c^-$ finishes before $c$ and
every member of $B_c^+$ starts after $c$.
In particular $B_c^-, E_c, B_c^+$ are pairwise disjoint.
At the two outer endpoints put $B_0^+=B_H^-=J$ and $E_0=E_H=\varnothing$.

\begin{lemma}[Two boundaries suffice]\label{lem:recover}
      At every node $[l,r]$ the comparison construction has
      \begin{equation}\label{eq:recover}
            U=B_l^+\cap B_r^- .
      \end{equation}
      In particular, replacing $r$ by $c$ gives the set $U_L$ and
      replacing $l$ by $c$ gives the set $U_R$ of \eqref{eq:children}.
\end{lemma}
\begin{proof}
      The assertion holds at the root. Suppose it holds for $[l,r]$.
      Consider the left child. By \eqref{eq:children}, we obtain
      $U_L$ by intersecting $U$ with $B_c^-$, since all predecessors
      of a job in $F_c^-$ finish before $c$. We need to show that
      forgetting the right endpoint $r$ does not add jobs to this set,
      i.e., that $B_l^+\cap B_c^-=U\cap B_c^-$.
      It suffices to show that the left-hand side is contained in $B_r^-$.
      First, $\downarrow F_c^-\subseteq B_r^-$ since $F_c^-\subseteq U$
      and $B_r^-$ is a down-set. Now take $i\in E_c$.
      If $i\in X\subseteq U\subseteq B_r^-$, its predecessors belong to
      $B_r^-$ by the same down-set property. If $i\in E_r$, they belong to $B_r^-$ by
      definition. Every other inherited $i$ crosses $l$, since it
      crosses an ancestor cut outside the interior of $[l,r]$. Hence,
      $i\in E_l$. If some predecessor of $i$ belonged to the up-set $B_l^+$,
      then so would $i$, contradicting $B_l^+\cap E_l=\varnothing$.
      This proves the claimed equality for the left child. Reversing
      time and the precedence order gives the claim for the right child.
\end{proof}

We are now ready to describe the dynamic program. By \eqref{eq:work}
and \eqref{eq:rounded}, it suffices to try horizons $H=N\tau$ with
$1\le N\le\lceil W_1/\tau\rceil+n$. For each horizon we allow starts at
multiples of $\tau$ and cuts at points $(i+1/2)\tau$ for integers $i$.
The state for an interval $[l,r]$ consists of its endpoints, the sets
$F_l^+$ and $F_r^-$ of at most $2K$ job indices each and the lists
$E_l$ and $E_r$ of at most $m$ crossing executions each. From these
we compute $B_l^+,B_r^-$ and $U$ by \eqref{eq:cones} and
\eqref{eq:recover}.

Multiplying the makespan bound of \cref{lem:insert} by $m$ gives
$W+(m-1)D+(m-1)H$. As $H$ is fixed, we minimise the contribution
of the jobs in $U$ to $W+(m-1)D$. Each of these jobs receives either
a rounded execution contained in $[l,r]$ or a label strictly inside
$[l,r]$. We count the work of a crossing job only in the interval in
which we first choose its execution.

Whenever we fix executions, we check that their allocations and grid
times are valid, that their rounded executions lie within the horizon
and that they satisfy the capacity and precedence constraints among
themselves. If the same job occurs in both lists, its records have to
agree and we count it only once. Among these executions, the list for
each endpoint has to contain precisely the ones crossing this endpoint.
We further require $B_l^+\cap E_l=B_r^-\cap E_r=\varnothing$. We
discard choices failing any of these tests and assign value $+\infty$
to a state for which no choice remains.

If $|U|<2K$, we enumerate all start times and allocations of the jobs
in $U$, retaining all of them. We check the resulting executions
together with the boundary records and minimise
$\sum_{j\in U}p_jt_j(p_j)$ over all feasible choices.

Otherwise, we try each cut $l<c<r$ and enumerate the following choices
for the new boundary.
\begin{enumerate}[label=\textnormal{(\roman*)},leftmargin=*,itemsep=3pt]
      \item Choose a nonempty set $X\subseteq U$ of at most $m$ jobs,
            and grid starts and allocations giving executions contained in
            $[l,r]$ and crossing $c$. Form $E_c$ from $X$ and exactly those
            executions of $E_l\cup E_r$ that cross $c$. Apply the validity
            tests to all fixed executions.
      \item Choose $F_c^-,F_c^+\subseteq U\setminus X$ of size at most
            $2K$ each. Form $B_c^-,B_c^+$ by \eqref{eq:cones}. Require
            $B_c^-,E_c,B_c^+$ to be pairwise disjoint.
      \item Pass the new boundary to both children, retaining the
            opposite old boundary in each. Check that the job sets satisfy
            \[
                  U_L=B_l^+\cap B_c^-=U\cap B_c^-,\qquad
                  U_R=B_c^+\cap B_r^-=U\cap B_c^+,
            \]
            as in \cref{lem:recover}. Give the remaining jobs
            $O_c=U\setminus(X\cup U_L\cup U_R)$ label $c$.
\end{enumerate}
Writing $V_L,V_R$ for the child values, minimise
\begin{equation}\label{eq:rec}
      V_L+V_R+\sum_{j\in X}p_jt_j(p_j)+\wt(O_c)+(m-1)\htp(O_c).
\end{equation}
Notice that we do not need to determine whether $c$ is a median.
The choice of the median and the application of \cref{lem:peel} only
serve to show that one of the enumerated choices is sufficiently good.
We next show that every choice accepted by the dynamic program yields
a feasible timetable when combined with the solutions of its children.

\begin{lemma}\label{lem:compose}
      Each finite root value is attained by a feasible timetable with
      that value of $W+(m-1)D$.
\end{lemma}
\begin{proof}
      We show by induction that the jobs in each interval together
      with its boundary records form a feasible timetable. At a leaf
      this follows from the tests.
      At a cut, $X,U_L,O_c,U_R$ partition $U$, since $B_c^-,E_c,B_c^+$
      are pairwise disjoint and $X$ is the set of new jobs in $E_c$.
      The children agree on $E_c$, and we pass each fixed execution
      to every child whose interior it meets. Capacity therefore holds
      on the whole interval.
      A crossing execution is one interval with the same allocation
      on both sides.

      Since $U_L$ is a down-set in $U$ and $U_R$ is an up-set in $U$,
      all comparisons between the three groups $U_L,O_c,U_R$ respect
      their time order. Within $O_c$ all nominal times equal $c$.
      Every job of $U$ comparable with a member of $E_c$ belongs to
      the corresponding child by \eqref{eq:cones}. Thus $O_c$ is
      incomparable with $E_c$, and the children check all comparisons
      with those records.

      It remains to check an old record absent from one child.
      A record absent from the right child crosses $l$ and finishes
      before $c$. It can precede any job of $O_c$ or $U_R$ without a
      timing conflict. No job in $U$ can precede it, since $B_l^+$
      is an up-set disjoint from $E_l$. The other case is symmetric.

      Each retained job is charged at its leaf or at the cut where it is
      chosen in $X$. Afterwards it is only an inherited record and belongs
      to no child's job set, since $B_c^-,E_c,B_c^+$ are disjoint.
      Each cut lies strictly inside its interval, and the interiors
      of the two child intervals are disjoint. Thus, every label occurs
      at a single cut and we count its contribution to $D$ exactly once.
\end{proof}

\begin{proof}[Proof of \cref{thm:fixed}]
      For each horizon $H$, let $V_H$ be the value of the root state.
      We choose a horizon minimising $V_H+(m-1)H$, reconstruct the
      corresponding timetable and apply \cref{lem:insert}. By
      \cref{lem:compose}, the makespan is at most this minimum divided
      by $m$.

      Consider the horizon of the comparison schedule. All its retained
      executions pass the feasibility tests, and \cref{lem:recover}
      shows that the algorithm considers the same two subproblems at
      each cut as in our construction. Hence, the value found by the
      dynamic program is at most the value of this construction.
      The retained jobs use their optimum allocations and the remaining
      jobs use one processor each, giving $W\le m\OPT$. Combining
      \eqref{eq:rounded} and \eqref{eq:grid}, we obtain
      \begin{align*}
            \Cmax &\le \frac{W}{m}+\left(1-\frac1m\right)(H+D)\\
                  &\le \OPT+\left(1-\frac1m\right)
                         \bigl((1+\delta/2)\OPT+(\delta/2)\OPT\bigr)\\
                  &\le (2-1/m+\delta)\OPT .
      \end{align*}

      Finally, there are $O(mn/\delta)$ grid points and possible
      horizons. We can describe a state and each choice in a transition
      by $O(K+m)$ job indices, grid positions and allocations. The same
      bound holds for the choices at a leaf. Thus, both the number of
      states and the number of choices per state are bounded by
      $(nm/\delta)^{O(K+m)}$. We process the states in increasing order
      of interval length. Each test, including the computation of
      $\htp(O_c)$, takes polynomial time. Each finite value is a sum
      of polynomially many rationals of polynomial encoding length.
      Since $K=\lceil 6m/\delta\rceil$, the running time is
      $(nm/\delta)^{O(m/\delta)}\operatorname{poly}(|I|)$.
\end{proof}

\section{Scheduling on a Large Number of Processors}\label{sec:many}

In the previous section we explicitly guessed the jobs executed at a
cut. As the number of these jobs can be as large as $m$, this approach
becomes expensive for large $m$. In this section we use the large number
of processors to our advantage. We first choose an execution for each
job independently of the other jobs. We will show that if we leave a
small fraction of the processors free in expectation, the total work
of the jobs we cannot start as planned is small.

Recall that both the total work divided by $m$ and the length of a
longest chain are lower bounds on the makespan for a given allocation.
To find allocations for which both quantities are small, we allow
fractional assignments. For each job $j$, let $x_{jp}\ge0$ denote the
fraction assigned to $p$ processors, where $\sum_{p=1}^m x_{jp}=1$.
We denote the fractional processing time and work of $j$ by $d_j$ and
$w_j$, respectively, and define
\[
      d_j=\sum_p x_{jp}t_j(p),\qquad
      w_j=\sum_p x_{jp}p\,t_j(p),\qquad
      W=\sum_j w_j,\qquad
      L=\max_{C\text{ chain}}\sum_{j\in C}d_j .
\]
We minimise $T=\max\{L,W/m\}$ by a linear program. To avoid a constraint
for each chain, we introduce a start time $s_j\ge0$ for each job and
require
\[
      s_i+d_i\le s_j\quad((i,j)\in E),\qquad
      s_j+d_j\le T\quad(j\in J),\qquad W\le mT .
\]
Indeed, for given fractional assignments we can start each job as soon
as its predecessors have finished, obtaining a makespan of $L$ if we
ignore the processor constraint. Conversely, the allocations and start
times of an optimum schedule give a feasible solution with $T=\OPT$.

Our goal is to turn the fractional solution into a schedule of makespan
close to $L+W/m$. Starting with the fractional schedule of length $L$
obtained by ignoring the processor constraint, we stretch the time axis
by roughly $W/m$. This gives us more flexibility in choosing when to
execute each job.

\begin{theorem}\label{thm:many}
      Let $k\ge8$ be an integer and
      $m\ge M(k)=4k^3\lceil\log_2(2k)\rceil$.
      From any rational fractional allocation one can construct a
      nonpreemptive schedule in deterministic polynomial time with
      \[
            \Cmax\le L+
            \left(\frac{1+1/k}{1-3/k}+\frac1k\right)\frac Wm .
      \]
\end{theorem}

The parameter $k$ determines how close the coefficient of $W/m$ is to
one. We will use the first term in this coefficient to extend the time
intervals of the jobs and the remaining $1/k$ to schedule the jobs
that could not be started at their chosen times.

\subsection{Finding a Time Window for Each Job}\label{sec:windows}

We start each job $j$ as early as possible with respect to the
fractional processing times, obtaining an interval $I_j=[s_j,s_j+d_j)$.
If $i\prec j$, the interval $I_i$ ends at or before the start of $I_j$.
Hence, we may extend these intervals by stretching the time axis and
still satisfy all precedences, provided that we execute each job
entirely in its extended interval. We call this interval the
\emph{window} of the job.

To see how much additional time a job needs, first consider an
execution on $p$ processors and suppose we want the job to use at
most $U$ processors in expectation at any fixed point in time. For
example, if $p=6$ and $U=2$, we can place three disjoint copies of
the execution in the window and choose one of them uniformly at random.
In general, $D=\lceil p/U\rceil$ disjoint copies suffice, as at most
one copy covers any given point in time. The required window length
is at most
\[
      \left\lceil\frac pU\right\rceil t_j(p)
      \le t_j(p)+\frac{p\,t_j(p)}{U}.
\]
Taking the weighted average over $p$ with weights $x_{jp}$, we see
that a window of length $d_j+w_j/U$ suffices for at least one of the
allocations. Thus, if we add $Y_j$ units of time to $I_j$, we can aim
for an expected load of $w_j/Y_j$.

The important observation is that by extending the time axis at a
single point we extend the intervals of \emph{all} jobs containing
this point. To make use of this, we partition $[0,L)$ at the endpoints
of the intervals $I_j$ into half-open intervals called \emph{cells}.
Let $A_j$ be the set of cells contained in $I_j$. If we add $y_e$
units of time to cell $e$, job $j$ gains $Y_j=\sum_{e\in A_j}y_e$
units of time. We would therefore like to choose the $y_e$ such that
\[
      \sum_e y_e\le W/P
      \qquad\text{and}\qquad
      \sum_{j:e\in A_j}\frac{w_j}{Y_j}\le P
      \quad\text{for every cell }e,
      \qquad P=(1-3/k)m .
\]
Here we leave $3m/k$ processors free in expectation to account for
rounding and for deviations from the expected load.

We will first show that such a choice exists. To compute the windows
using rational linear programming, we use the fact that the expected
load of a job assigned $r$ processors with $D$ disjoint possible
executions is either zero or $r/D$. We will bound the number of these
executions by $D_{\max}$, where
\[
      \alpha=\min\{1,m/(2kn)\},\qquad
      D_{\max}=\lceil k/\alpha\rceil,\qquad
      \mathcal Z=\{r/D:r\in[m],\ D\in[D_{\max}]\}.
\]
The choice of $\alpha$ allows us to increase the expected load of each
job by at most $\alpha$ at a total cost of at most $m/(2k)$ processors.
For each job $j$, let $b_j$ be an upper bound on the expected load
we allow before this increase. We only need $b_j$ to be at least as
large as every $z\in\mathcal Z$ with $z\le w_j/Y_j$.

\begin{lemma}\label{lem:mass}
      In polynomial time we can find nonnegative rational numbers $y_e$
      and $b_j$ such that, for $Y_j=\sum_{e\in A_j}y_e$, we have
      \begin{align}
            \sum_e y_e &\le W/P, &
            \sum_{j:e\in A_j}b_j &\le P\quad\text{for each cell }e,
            \label{eq:mass}\\
            Y_j &>0, &
            z\in\mathcal Z,\ z\le w_j/Y_j &\ \Longrightarrow\ z\le b_j .
            \label{eq:mass-use}
      \end{align}
\end{lemma}
\begin{proof}
      We first distribute $W/P$ units of time among the cells and denote
      the fraction assigned to cell $e$ by $\pi_e$. We want to assign
      more time to a cell if the jobs containing it have a large total
      expected load. To this end, let $\pi(A_j)=\sum_{e\in A_j}\pi_e$
      and choose $\pi_e\ge0$ with $\sum_e\pi_e=1$ maximising
      \[
            \sum_j w_j\log\pi(A_j).
      \]
      We use this objective, familiar from proportional
      fairness~\cite{KMT98}, since its derivative with respect to
      $\pi_e$ is precisely
      \[
            g_e=\sum_{j:e\in A_j}\frac{w_j}{\pi(A_j)} .
      \]
      A maximum with all $\pi(A_j)>0$ exists, as the uniform distribution
      has finite objective value and the objective tends to $-\infty$
      if any $\pi(A_j)$ tends to zero.

      Observe that the weighted average of these derivatives is
      \[
            \sum_e\pi_e g_e
            =\sum_j\frac{w_j}{\pi(A_j)}\sum_{e\in A_j}\pi_e=W .
      \]
      If $g_e>W$ for some cell $e$, we could increase the objective by
      moving a small fraction of the entire distribution to this cell.
      Indeed, the directional derivative towards the unit vector of $e$
      is $g_e-\sum_f\pi_fg_f=g_e-W$. Hence $g_e\le W$ for every cell.
      Setting $y_e=(W/P)\pi_e$ and $b_j=w_j/Y_j$, we obtain
      $\sum_{j:e\in A_j}b_j=(P/W)g_e\le P$, as desired.

      The maximiser need not be rational. To find a rational solution,
      we replace the requirement $b_j\ge w_j/Y_j$ by a finite set of
      linear inequalities. For every $z\in\mathcal Z$, the tangent to
      $w_j/Y_j$ at $Y_j=w_j/z$ gives the inequality
      \begin{equation}\label{eq:tangent}
            b_j\ge 2z-z^2Y_j/w_j .
      \end{equation}
      The solution constructed above satisfies all these inequalities,
      since $w_j/Y_j-(2z-z^2Y_j/w_j)=(w_j-zY_j)^2/(w_jY_j)\ge0$.

      We now solve the linear program consisting of \eqref{eq:mass},
      \eqref{eq:tangent} and nonnegativity. Since every $A_j$ is
      nonempty, we have $b_j\le P$. Taking $z=m$ in \eqref{eq:tangent}
      therefore rules out $Y_j=0$. Furthermore, whenever $z\le w_j/Y_j$,
      the right-hand side of \eqref{eq:tangent} is at least $z$, proving
      \eqref{eq:mass-use}. There are at most $mD_{\max}$ values of $z$
      and $D_{\max}\le 1+k+2k^2n/m$. As the input lists $m$ processing
      times for each job, the linear program has polynomial size in
      the input length and $k$. Thus, we can find a rational solution
      of polynomial encoding length in polynomial time.
\end{proof}

We extend each cell $e$ by $(1+1/k)y_e$ units of time, preserving the
order of the cells. The additional factor of $1+1/k$ will allow us to
round the number of processors assigned to a job. Denoting the resulting
window of $j$ by $J_j$ and the new makespan of the windows by $H_0$,
we obtain
\begin{equation}\label{eq:window}
      |J_j|=d_j+(1+1/k)Y_j,\qquad
      H_0\le L+(1+1/k)W/P .
\end{equation}
Since the set of jobs covering a cell remains unchanged, the sum of
the $b_j$ over the windows containing any point in time is at most $P$.

\subsection{Choosing an Execution for Each Job}

The argument at the beginning of \cref{sec:windows} bounds the expected
number of processors used by a job. However, consider a job with two
disjoint possible executions on $m/2$ processors each. At any fixed
time covered by the first execution, the expected load is $m/4$.
If we choose this execution, the actual load exceeds the expectation
by $m/4$. For large $k$, this single job could use up all the
processors we have kept free.

Suppose we choose uniformly among $D$ disjoint executions on $r$
processors. At a point covered by one of these executions, the largest
possible increase over the expected load is $r-r/D$. Thus, to bound
this increase by $k$, we need to restrict the number of processors
only if we have several possible executions. The following lemma shows
that the extra time provided in \eqref{eq:window} suffices to do so.

\begin{lemma}\label{lem:choices}
      For each job $j$ one can find $r\in[m]$, $D\in[D_{\max}]$ with
      \[
            D t_j(r)\le |J_j|,\qquad r/D\le b_j+\alpha,\qquad
            r(1-1/D)<k .
      \]
\end{lemma}
\begin{proof}
      Fix a job $j$ and let $U=w_j/Y_j$. As in our initial
      observation, for an allocation of $r$ processors we would like
      to use $\lceil r/U\rceil$ copies. In order to bound the number
      of copies even for very small $U$, we set $v=\max\{U,\alpha\}$
      and take $D=\lceil r/v\rceil$. Then
      \[
            r(1-1/D)\le (D-1)v .
      \]
      To keep the right-hand side strictly below $k$, we allow at most
      $D_0=\lceil k/v\rceil$ copies. The largest integer allocation
      satisfying $r\le D_0v$ is $r_0=\lfloor D_0v\rfloor$. In particular,
      $r_0\ge k$, which will bound the loss due to rounding down.

      For each allocation $p$ with $x_{jp}>0$ we now consider the pair
      \[
            r=\min\{p,r_0\},\qquad D=\lceil r/v\rceil .
      \]
      By construction, $1\le D\le D_0\le D_{\max}$, since $r\le r_0\le D_0v$ and
      $v\ge\alpha$, and $r/D\le v$.
      If $v=U$, then $r/D\in\mathcal Z$ and $r/D\le U$, so
      \eqref{eq:mass-use} gives $r/D\le b_j$. Otherwise $r/D\le\alpha$.
      Moreover, $(D-1)v\le(D_0-1)v<k$.

      It remains to show that at least one of these pairs fits in
      $J_j$. Write $t=t_j(p)$. If $r=p$, then $Dt\le t+pt/v$.
      When $r<p$ we have $r=r_0$, and monotone work gives
      $t_j(r_0)\le pt/r_0$. With $D\le D_0$, $D_0v<r_0+1$ and $r_0\ge k$,
      \[
            D t_j(r)\le \frac{D_0pt}{r_0}
            \le \frac{r_0+1}{r_0}\frac{pt}{v}
            \le (1+1/k)\frac{pt}{v} .
      \]
      Since $v\ge U$, in both cases $D t_j(r)\le t+(1+1/k)pt/U$.
      Averaging the right-hand side with the weights $x_{jp}$ gives
      exactly $d_j+(1+1/k)Y_j$. At least one of the tested pairs fits.
\end{proof}

For each job we fix a pair as in \cref{lem:choices}. Starting at the
beginning of its window, we place $D$ consecutive half-open intervals
of length $t_j(r)$ and allocation $r$. We call these executions
\emph{proposals}. For each job we choose one proposal uniformly at
random, independently of the other jobs.
At any fixed time the job's contribution $X$ to the load is either
identically zero or $r$ with probability $1/D$ and zero otherwise. Hence
\begin{equation}\label{eq:center}
      \E X\le b_j+\alpha,\qquad X-\E X\le k,\qquad
      \operatorname{Var}(X)\le k\,\E X .
\end{equation}
Indeed, for the two-point distribution the variance equals
$r(1-1/D)\E X$. A job with $D=1$ may use many processors, but it
contributes no variance.

We now reserve one processor for the jobs we cannot start at their
chosen times. We consider the chosen proposals in order of their start
times, breaking ties by job index. If at least $r$ of the other $m-1$
processors are free at the start of a proposal using $r$ processors,
we assign the job to any $r$ of them. Otherwise, we reject the proposal.

Our aim is to bound the time needed to execute the rejected jobs on
the reserved processor. For this, we only need to bound the probability
that a particular job is rejected. Let $Z_j$ be the total number of
processors required at the proposed start of $j$ by \emph{all} chosen
proposals covering this point, including $j$ itself, rejected proposals
and all ties. If $j$ is rejected, the proposals already accepted and
$j$ together require more than $m-1$ processors at this point. Hence,
$Z_j\ge m$. The advantage of considering $Z_j$ is that once we fix the
proposal of $j$, the contributions of all other jobs are independent.

\begin{lemma}\label{lem:overload}
      Conditional on any specified proposal of $j$, the probability
      that $Z_j\ge m$ is at most $1/(km)$.
\end{lemma}
\begin{proof}
      At the specified start the other jobs still contribute independent
      loads. Fixing $j$ raises its contribution above its unconditional
      mean by at most $k$ by \eqref{eq:center}. The conditional mean $\nu$
      of $Z_j$ therefore satisfies
      \[
            \nu\le P+n\alpha+k\le (1-2/k)m .
      \]
      Indeed, the $b_j$ of the windows containing the start sum to at
      most $P$ by \eqref{eq:mass}. The additional load is bounded by
      $n\alpha\le m/(2k)$ and $k\le m/(2k)$, since $m\ge M(k)\ge2k^2$.
      By \eqref{eq:center}, the sum of the conditional variances is at
      most $k\nu\le km$.

      We have to bound the probability of exceeding the mean by at
      least $2m/k$. For this we only need an upper bound on the
      deviation of each contribution, which is exactly what
      \eqref{eq:center} provides. Set $\lambda=1/k^2$. For a centred
      contribution $Y=X-\E X$,
      $\lambda Y\le1/k\le1$. The inequality $e^x\le1+x+x^2$ for $x\le1$
      gives $\E e^{\lambda Y}\le\exp(\lambda^2\operatorname{Var}(X))$.
      Multiplying these estimates over the independent other jobs, and
      applying Markov's inequality with $m-\nu\ge2m/k$, yields
      \[
            \Pr(Z_j\ge m\mid\text{specified proposal})
            \le \exp(-2\lambda m/k+\lambda^2km)
            =e^{-m/k^3}\le 1/(km).
      \]
      For the last step, $m/k^3-\log(km)$ is increasing for $m\ge M(k)$.
      At $m=M(k)$, writing $b=\lceil\log_2(2k)\rceil$, we have
      $4k^4b\le(2k)^5\le 2^{5b}$, so $\log(4k^4b)\le5b\log 2<4b$.
\end{proof}

\begin{proof}[Proof of \cref{thm:many}]
      Recall that $u_j=t_j(1)$. By work monotonicity we have
      $u_j\le w_j$. To bound the time needed to execute the rejected
      jobs on one processor, we apply \cref{lem:overload} and obtain
      \[
            \sum_{j\text{ rejected}}u_j
            \le Y\coloneqq\sum_j u_j\ind_{\{Z_j\ge m\}},
            \qquad
            \E Y\le \frac{\sum_j u_j}{km}\le\frac W{km}.
      \]
      We can obtain this bound deterministically by fixing the proposal
      of one job at a time. At each step we choose a proposal minimising
      the conditional expectation of $Y$. As the current expectation is
      the average over these choices, we end up with $Y\le W/(km)$.

      To compute the conditional expectation, consider the summand for
      job $j$ and fix one of its possible starts. At this time we know
      the load of $j$ and of all jobs whose proposals have already been
      fixed. For each remaining job we count how many of its proposals
      cover this time, giving the distribution of its load. We add the
      loads one job at a time by convolving their distributions, keeping
      the states $0,\ldots,m$ and combining all loads of at least $m$
      in state $m$. The probability of state $m$ is the probability
      that $Z_j\ge m$ for the given start. We average over the remaining
      possible starts of $j$ and multiply by $u_j$. All computations
      take polynomial time in the input length and $k$, since the
      product of the numbers of proposals has polynomial bit length
      and is a common denominator for the probabilities.

      We finally describe how to add the rejected jobs without violating
      a precedence constraint. Simply appending them to the schedule
      may be infeasible, since a rejected job might have an accepted
      successor. We therefore insert each rejected job at its proposed
      start, delaying the start of the accepted jobs as in
      \cref{lem:insert}.

      More precisely, let $g_a$ be the sum of the one-processor times
      of the rejected jobs with proposed start $a$ and put
      $G(a)=\sum_{b<a}g_b$. We execute these jobs consecutively on the
      reserved processor in $[a+G(a),a+G(a)+g_a)$. Accepted jobs with
      proposed start $a$ now start at $a+G(a)+g_a$ and keep their
      assigned processors and processing times.

      Consider any job with proposed interval $[s,f)$. Its actual start
      is at least $s+G(s)$ and it finishes by $f+G(f)$, since $s<f$
      implies $G(s)+g_s\le G(f)$. Thus, two disjoint proposed intervals
      remain in the same order. This proves both that the accepted jobs
      on each processor are disjoint and that all precedences are
      satisfied, as the windows of comparable jobs are ordered.
      The total time added is at most $Y$. By \eqref{eq:window}, we get
      \[
            \Cmax\le H_0+Y
            \le L+(1+1/k)\frac WP+\frac W{km}
            =L+\left(\frac{1+1/k}{1-3/k}+\frac1k\right)\frac Wm .\qedhere
      \]
\end{proof}

We can now combine the two algorithms. Only the threshold $M(k)$
determines which algorithm we apply, and we can choose $k$ solely as
a function of the desired accuracy.

\begin{proof}[Proof of \cref{thm:main}]
      We may assume $0<\varepsilon\le1$. Set $k=\lceil8/\varepsilon\rceil$.
      For $m\ge M(k)$ apply \cref{thm:many} to an optimum basic, hence
      rational, solution of the linear program. Its value is at most
      $\OPT$, so $L,W/m\le\OPT$. Using $1-3/k\ge5/8$ for $k\ge8$,
      \[
            \frac{1+1/k}{1-3/k}+\frac1k-1
            =\frac1k\left(\frac4{1-3/k}+1\right)\le\frac8k ,
      \]
      we obtain $\Cmax\le L+(1+8/k)W/m\le(2+\varepsilon)\OPT$.

      For $m<M(k)$ we apply \cref{thm:fixed} with $\delta=8/k$.
      Since $\delta\le\varepsilon\le1$, we obtain a makespan of at
      most $(2-1/m+\delta)\OPT\le(2+\varepsilon)\OPT$. For fixed
      $\varepsilon$ the number of processors in this second case
      is bounded by a constant. In particular,
      the exponent $O(m/\delta)$ there is
      $O(\varepsilon^{-4}\log(2/\varepsilon))$, since
      $m/\delta<kM(k)/8=k^4\lceil\log_2(2k)\rceil/2$ and $k\le9/\varepsilon$.
\end{proof}

\section{Hardness of Approximation Below Two}\label{sec:lower}

In order to prove \cref{thm:hard}, we again consider the two lower
bounds on the makespan used in the previous section. A large number
of independent jobs may require almost all processors for a long time,
whereas a long chain of jobs may take just as much time using only a
small fraction of the processors. If we can execute both sets of jobs
simultaneously, the makespan is close to the larger of the two bounds.
If the precedence constraints force us to execute them consecutively,
the makespan is close to their sum.

Following Bazzi and Norouzi-Fard~\cite[Section~4.2]{BN15}, we alternate
layers of independent jobs with layers of chains. We would like to
distinguish between two cases. In the first case, we can partition
each layer into blocks and start the first blocks of the next layer
while the last blocks of the current layer are still running. In the
second case, almost all jobs of a layer have to wait for almost all
jobs of the preceding layer to finish. The following lemma gives
precisely the precedence constraints we need. We first show how to use
the lemma and then prove it in the remainder of this section.

\Needspace{12\baselineskip}
\begin{lemma}[Layered graph gap]\label{lem:layers}
      Fix an integer $q\ge4$. There is a polynomial-time reduction from
      \textnormal{\textsc{3-Sat}} to a directed graph with $2q$ layers
      $V_0,\ldots,V_{2q-1}$ of $N$ vertices each, where $q$ divides $N$.
      Arcs go only from $V_i$ to $V_{i+1}$. The following properties hold.
      \begin{description}[font=\normalfont\scshape,leftmargin=12mm]
            \item[Yes] If the formula is satisfiable, each layer admits
                  a partition into $q$ blocks of size $N/q$, numbered from
                  $0$ to $q-1$. The block numbers $c(x)$ satisfy
                  $c(x)\le c(y)+1$ on every arc $x\to y$.
            \item[No] If the formula is unsatisfiable, every two sets of
                  $N/q$ vertices in consecutive layers have an arc from the
                  first set to the second.
      \end{description}
\end{lemma}

\begin{proof}[Proof of \cref{thm:hard} assuming \cref{lem:layers}]
      Choose an integer $q>13/\varepsilon$ and construct the graph of
      \cref{lem:layers}. We replace each vertex in an even layer by
      $q^4$ independent jobs and each vertex in an odd layer by a chain
      of $2q$ jobs. For each arc $x\to y$, all jobs corresponding to $x$
      have to finish before any job corresponding to $y$ can start.
      We call the jobs corresponding to one vertex a \emph{group}.
      Every job has processing time $t(p)=(1+1/p)/2$ on $p$ processors.

      To motivate the number of processors, consider one block of
      $N/q$ groups in an even layer. We can execute the entire block
      in one time unit by assigning one processor to each of its
      $(N/q)q^4=q^3N$ jobs. Thus, the $q$ blocks together take $q$ time
      units. On the other hand, assigning $q$ processors to each job
      of a chain gives a processing time of $2q\,t(q)=q+1$ for the
      chain. Even if all $qN$ chains of the entire instance run in
      parallel, they require only $q^2N$ processors. We therefore set
      $m=q^3N+q^2N$. \Cref{tab:groups} summarises these assignments.

      \begin{table}[htbp]
            \centering
            \caption{Groups in the reduction. The last two columns describe
                  the schedule for a satisfiable formula.}
            \label{tab:groups}
            \begin{tabular}{@{}llcc@{}}
                  \toprule
                  Layer & Group at one vertex    & Processors per job & Group duration $d_i$ \\
                  \midrule
                  Even  & $q^4$ independent jobs & $1$                & $1$                  \\
                  Odd   & A chain of $2q$ jobs   & $q$                & $q+1$                \\
                  \bottomrule
            \end{tabular}
      \end{table}

      Suppose first that the formula is satisfiable. We start the
      blocks of each layer one time unit apart in the order given by
      \cref{lem:layers}. Since an arc can go back by one block, we
      leave one additional time unit between the completion of the
      first block of a layer and the start of the first block of the
      next layer. More precisely, let $o_0=0$ and
      $o_{i+1}=o_i+d_i+1$, where $d_i$ is the duration of a group in
      layer $i$. We start the group of $x\in V_i$ at time $o_i+c(x)$,
      executing its jobs simultaneously in even layers and consecutively
      in odd layers. For each arc $x\to y$ we have
      \[
            o_i+c(x)+d_i\le o_i+d_i+1+c(y)=o_{i+1}+c(y).
      \]
      Hence, all precedence constraints are satisfied. Consecutive
      even layers start $q+4$ time units apart and each finishes after
      $q$ time units. Thus, at most one even block is running at any
      time, leaving the $q^2N$ processors needed for the chains.
      As the last block of a layer starts $q-1$ time units after its
      first block, the makespan is at most
      \begin{equation}\label{eq:yes-time}
            (q-1)+\sum_{i=0}^{2q-1}d_i+(2q-1)=q^2+5q-2 .
      \end{equation}

      Suppose now that the formula is unsatisfiable and consider an
      arbitrary feasible schedule. We show that almost all groups of
      each layer have to finish before a substantial part of the next
      layer can start. A group starts when its first job starts and
      finishes when its last job finishes. Let $T_{-1}=0$ and let $T_i$
      be the earliest time by which at least $N-N/q$ groups of layer
      $i$ have finished.

      We claim that for $i>0$ fewer than $N/q$ groups of layer $i$ can
      start strictly before $T_{i-1}$. Indeed, by the minimality of
      $T_{i-1}$, more than $N/q$ groups of the previous layer finish at
      or after $T_{i-1}$, and none of them can have an arc to such an
      early starter. If there were at least $N/q$ early starters,
      this would contradict the \no\ case of \cref{lem:layers}.

      At least $N-N/q$ groups have finished by $T_i$ and at most
      $N/q$ of them started before $T_{i-1}$. Thus, at least
      $(1-2/q)N$ groups of layer $i$ execute entirely in
      $[T_{i-1},T_i]$. In particular, these intervals are ordered.
      Since $p\,t(p)=(p+1)/2\ge1$, we obtain for each even layer
      \[
            T_i-T_{i-1}\ge\frac{(1-2/q)Nq^4}{q^3N+q^2N}
            =q\left(1-\frac3{q+1}\right).
      \]
      In an odd layer a single complete chain takes at least $q$ time
      units, since each job lasts at least $1/2$. The schedule has length
      at least $T_{2q-1}$. Summing over the $q$ even and $q$ odd layers gives
      \begin{equation}\label{eq:no-time}
            \OPT\ge q^2\left(2-\frac3{q+1}\right)>q(2q-3).
      \end{equation}

      Since \eqref{eq:yes-time} is below $q(q+5)$, the ratio of the
      lower to the upper bound exceeds
      $(2q-3)/(q+5)=2-13/(q+5)>2-\varepsilon$. Hence a
      $(2-\varepsilon)$-approximation would return a makespan below
      $q(2q-3)$ precisely for satisfiable formulas. A path visits at
      most one group per layer and contains at most $q(2q+1)$ jobs.
      All jobs, arcs and explicit rational tables have polynomial
      total size for fixed $q$.
\end{proof}

Replacing the moldable jobs by ordinary unit jobs gives the same
threshold for classical precedence scheduling.

\begin{corollary}\label{cor:unit}
      For every fixed $0<\varepsilon<1$ it is NP-hard to approximate
      $P\mid\mathrm{prec},p_j=1\mid\Cmax$ within $2-\varepsilon$.
      The statement also holds if preemption is allowed.
\end{corollary}
\begin{proof}
      Keep $q$ and $m$ from the proof of \cref{thm:hard}. Give every
      job unit duration on one processor and shorten each odd-layer
      chain to $q$ jobs, so odd groups have duration $d_i=q$. With the
      offsets $o_i$ recomputed from these durations, the start times of
      the \yes\ case remain feasible, each chain now needs one
      processor, and the horizon is at most $q^2+4q-2<q(q+5)$. The ratio
      computation in the proof of \cref{thm:hard} therefore applies
      unchanged.

      In the \no\ case, the argument using $T_i$ depends only on the
      first start and the last completion of each group. It therefore
      applies even if jobs may be preempted. Each even group still
      requires $q^4$ units of work and each odd group contains a chain
      of length $q$. Hence, \eqref{eq:no-time} remains valid.
\end{proof}

\subsection{Constructing the Layered Graph}\label{sec:graph}

It remains to prove \cref{lem:layers}. We use the following hardness
result for Uniform Sparsest Cut. We state the bound on the total edge
weight explicitly, since we will need it to show that the number of
vertices in a layer is polynomial in the input size.

\begin{lemma}[{\cite[Lemma~3]{Bon26}}]\label{lem:cut}
      For every fixed integer $h\ge1$ a polynomial-time reduction maps
      a \textnormal{\textsc{3-Sat}} instance to an undirected graph on $n\ge2$ vertices
      with nonnegative rational edge weights of sum at most $W_0(h)$,
      a constant depending only on $h$. For $A\subseteq[n]$ write
      $p_A=|A|/n$ and let $\partial A$ be its crossing edges.
      Put $\eta=1/40000$.
      \begin{description}[font=\normalfont\scshape,leftmargin=12mm]
            \item[Yes] For a satisfiable formula some $A$ has
                  $p_A\in[\eta,1-\eta]$ and $w(\partial A)\le1$.
            \item[No] For an unsatisfiable formula every $A$ satisfies
                  $w(\partial A)\ge h p_A(1-p_A)$.
      \end{description}
\end{lemma}

To see how the formulation above follows from Bonnet's lemma, note that
a cut $A$ separates $|A|(n-|A|)$ pairs of vertices. For unit demands,
a lower bound of $h/n^2$ on the sparsity therefore gives
$w(\partial A)\ge h p_A(1-p_A)$. Bonnet derives this result from
the reduction in~\cite[Sections~7--8]{OAI26c}.

We first describe the idea of our construction. Suppose we are given
a sparse balanced cut $A$. We want to use this cut to order the vertices
of each layer. If each vertex were simply a vertex of the cut graph,
membership in $A$ would only distinguish two classes. Instead, we use
a word of length $d$ for each vertex and count how many of its letters
represent vertices in $A$. This gives us many possible scores by which
we can order the words.

The remaining difficulty is to relate the arcs between two layers to
the weight of the cut. For this purpose, each letter represents a set
of either one or two vertices, called its \emph{support}. Most letters
represent the same single vertex in every layer. For the remaining
letters we start with one endpoint of an edge and may add the other
endpoint in a later layer. Observe that adding the second endpoint can change
whether the support intersects $A$ only if the edge crosses the cut.
By choosing the frequency of each edge according to its weight, we can
thus express the change in the distribution of scores in terms of the
cut weight.

Fix $q\ge4$ and let $b=2q$ be the number of layers. For the remainder
of the construction, $n$ denotes the number of vertices of the cut graph.
We choose the parameters, including the integer $h$ in \cref{lem:cut},
at the end of the proof. To represent the weights by a polynomial number
of copies of each edge, we merge parallel edges, discard loops and round
the edge weights upwards. Let
\[
      u_e=\frac{\lceil n^2w_e\rceil}{n^2},\qquad
      W=h+\sum_e u_e,\qquad h\le W\le h+W_0(h)+1.
\]
The lower bound in the \no\ case is preserved since $u_e\ge w_e$.
There are at most $n^2/2$ edges and the weight of each edge increases
by less than $1/n^2$. Thus, in the \yes\ case we still have a balanced
cut $A$ with $u(\partial A)\le2$.

For an integer $R\ge2$ let $r=1/R$. We use the alphabet
\[
      \Omega=[n]\times[R]\times[n^2W]\times[b]\times\{0,1\}
\]
with the uniform distribution $\mu$. We assign $n^2u_e$ positions
of the third factor to each edge $e$ and leave $hn^2$ positions blank.
We number the two endpoints of each edge arbitrarily, using the numbers
$0$ and $1$. For a letter $\omega=(v,j,s,t,z)$ we define its support
$S_i(\omega)$ in layer $i\in\{0,\ldots,b-1\}$ as follows.
\begin{itemize}[leftmargin=*,itemsep=2pt]
      \item If $j\ne1$ or $s$ is blank, use $\{v\}$.
      \item Otherwise $s$ belongs to an edge $e$. Use the singleton
            consisting of endpoint $z$ of $e$ if $t>i$, and both endpoints
            of $e$ if $t\le i$.
\end{itemize}
For a set $A\subseteq[n]$, let $a_i(A)$ be the probability that
$S_i(\omega)$ intersects $A$ for a uniformly chosen letter $\omega$.
Write $\lambda=r/W$ and $\beta=\lambda h/(2b)$. The support can
differ from $\{v\}$ only if $j=1$, which occurs with probability $r$.
The probability that $j=1$ and $s$ belongs to a particular edge $e$
is $ru_e/W=\lambda u_e$. Such an edge gives a new intersection with
$A$ in the transition from $i$ to $i+1$ precisely if it crosses the
cut, $t=i+1$ and $z$ selects the outside endpoint. The last two events
have joint probability $1/(2b)$. Hence
\begin{equation}\label{eq:shift}
      |a_i(A)-p_A|\le r,\qquad
      a_{i+1}(A)-a_i(A)=\frac{\lambda}{2b}u(\partial A).
\end{equation}

In particular, for a sparse cut the probability of meeting $A$
changes only slightly from one layer to the next. In the \no\ case,
it increases by at least $\beta p_A(1-p_A)$ for every set $A$. We
will use these two consequences of \eqref{eq:shift} separately.

We now choose integers $L\ge1$ and $k\ge0$ and set $d=L^2$. Each
layer consists of all words in $\Omega^d$. Since $b=2q$ divides $|\Omega|$, the layer size
$N=|\Omega|^d$ is divisible by $q$. Draw an
arc from $x$ in layer $i$ to $y$ in layer $i+1$ precisely when
\begin{equation}\label{eq:arc}
      \#\{j\in[d]:S_i(x_j)\not\subseteq S_{i+1}(y_j)\}\le k .
\end{equation}
Why do we allow up to $k$ exceptions? Even two large sets of words
can impose incompatible conditions on the first coordinate, making
inclusion in every coordinate impossible. On the other hand, each
exception can decrease the number of coordinates meeting $A$ by at
most one. We will choose $k$ small compared with $L=\sqrt d$ to
control this decrease.

Suppose first that the formula is satisfiable and fix a set $A$ with
$p_A\in[\eta,1-\eta]$ and $u(\partial A)\le2$. To determine the
block of a word $x$ in layer $i$, we give it the score
\[
      Z_i(x)=\#\{j\in[d]:S_i(x_j)\cap A\ne\varnothing\}.
\]
We order each layer by increasing score, breaking ties arbitrarily,
and divide this order into $q$ consecutive blocks of equal size.
For an arc $x\to y$ we know that $Z_{i+1}(y)\ge Z_i(x)-k$. To turn
this inequality into a bound on the block numbers, we have to account
for two effects. Many words could have almost the same score as $x$,
and the distribution of scores could change from layer $i$ to layer
$i+1$. The two terms in the following lemma bound these effects.

\begin{lemma}\label{lem:rank}
      Put $C=2/\sqrt\eta=400$. The block numbers satisfy the
      \yes\ condition of \cref{lem:layers} if
      \begin{equation}\label{eq:yes-bound}
            (2k+1)C/L+\frac{2d\beta}{h(k+1)}\le 1/q .
      \end{equation}
\end{lemma}
\begin{proof}
      To compare the score distributions, we evaluate the two scores
      on the \emph{same} uniformly chosen word $U$,
      writing $X=Z_i(U)$ and $Y=Z_{i+1}(U)$. Then
      $X\sim\operatorname{Bin}(d,a_i(A))$ by independence of the $d$
      letters. Moreover, $X\le Y$ since
      $S_i(\omega)\subseteq S_{i+1}(\omega)$ for every letter.
      By \eqref{eq:shift} and $u(\partial A)\le2$,
      \[
            \E(Y-X)\le d\lambda/b=2d\beta/h .
      \]
      Write $a=a_i(A)$. The uniform singleton part has mass at least
      $1-r\ge1/2$, so $a\ge(1-r)p_A$ and $1-a\ge(1-r)(1-p_A)$ are at
      least $\eta/2$. Hence $a(1-a)\ge\eta/4$.
      Consequently, the probability of any single score is at most
      $1/\sqrt{da(1-a)}\le C/L$.
      For completeness, Fourier inversion bounds any atom by
      \[
            \frac1{2\pi}\int_{-\pi}^{\pi}|1-a+ae^{it}|^d\,dt
            \le \frac1{2\pi}\int_{\mathbb R}
            \exp\left(-\frac{2da(1-a)t^2}{\pi^2}\right)\,dt
            \le\frac1{\sqrt{da(1-a)}} ,
      \]
      using $|1-a+ae^{it}|^2=1-4a(1-a)\sin^2(t/2)$ and
      $\sin(|t|/2)\ge |t|/\pi$ on $[-\pi,\pi]$.

      Number ranks from $0$ to $N-1$. On an arc $x\to y$, let
      $s=Z_i(x)$. By \eqref{eq:arc}, $Z_{i+1}(y)\ge s-k$, since each
      inclusion $S_i(x_j)\subseteq S_{i+1}(y_j)$ preserves a meeting with $A$.
      Bounding the rank of $x$ by counting scores at most $s$, and
      that of $y$ from below by counting scores strictly below $s-k$,
      gives
      \begin{align*}
            \frac{\operatorname{rank}(x)-\operatorname{rank}(y)}{N}
             & \le \Pr(X\le s)-\Pr(Y\le s-k-1)        \\
             & \le \Pr(s-2k\le X\le s)+\Pr(Y-X>k)     \\
             & \le (2k+1)C/L+\frac{2d\beta}{h(k+1)} .
      \end{align*}
      The second inequality follows by considering $X<s-2k$ and
      $Y-X\le k$ together. The last uses Markov's inequality and
      integrality. By \eqref{eq:yes-bound} the ranks can decrease by at
      most $N/q$, so the block number
      $c(x)=\lfloor q\operatorname{rank}(x)/N\rfloor$ decreases by at most
      one.
\end{proof}

\subsection{Finding an Arc Between Two Large Sets}\label{sec:expansion}

Suppose now that the formula is unsatisfiable. Consider two sets of
words, one in layer $i$ and one in layer $i+1$, each containing at
least a $1/q$ fraction of its layer. To find an arc between these
sets, we choose a uniformly distributed word from each set. We are
free to correlate the two choices. Our goal is to do so in such a
way that the expected number of coordinates violating the inclusion
in \eqref{eq:arc} is less than $k+1$. Then some pair of words has
at most $k$ such coordinates.

We choose the words one coordinate at a time. If both next letters
were uniformly distributed, we could simply choose the same letter
twice, since $S_i(\omega)\subseteq S_{i+1}(\omega)$. Restricting the
words to the given sets changes the distribution of their letters.
To measure this change, we use the relative entropy of a distribution
$P$ on $\Omega$ with respect to the uniform distribution $\mu$,
\[
      D_P=\KL(P\Vert\mu)=
      \sum_{\omega:P(\omega)>0}P(\omega)\log\frac{P(\omega)}{\mu(\omega)},
\]
where we use natural logarithms. We use relative entropy because
conditioning a uniform word on a set of density at least $1/q$ costs
at most $\log q$ in relative entropy, independently of the length
of the word. We will distribute this bound over the coordinates.

We first consider a single coordinate. Let $P$ and $Q$ be the two
distributions of the next letter and put $D=D_P+D_Q$. A
\emph{coupling} of $P$ and $Q$ is a joint distribution with these
marginals. For $F\subseteq\Omega$, let $\Gamma F$ consist of all
letters $\omega'$ for which $S_i(\omega)\subseteq S_{i+1}(\omega')$
for some $\omega\in F$.

\begin{lemma}\label{lem:coupling}
      There is a coupling of $X\sim P$ and $Y\sim Q$ satisfying
      \[
            \Pr(S_i(X)\not\subseteq S_{i+1}(Y))
            \le (1+2/\beta)D+2\sqrt{2rD}.
      \]
\end{lemma}
\begin{proof}
      Our aim is to pair as much of the probability mass of $P$
      as possible with letters of $Q$ containing the corresponding
      support. For any set $F$, at most $Q(\Gamma F)$ of its mass
      $P(F)$ can be paired in this way. By the max-flow min-cut
      theorem, the minimum probability of a failed inclusion is exactly
      \begin{equation}\label{eq:defect}
            \max_{F\subseteq\Omega}\{P(F)-Q(\Gamma F)\}.
      \end{equation}
      Indeed, send flow from a source to left letters with capacities
      $P$, across allowed inclusions with unlimited capacity, and from
      right letters to a sink with capacities $Q$. The minimum cut has
      value one minus \eqref{eq:defect}. Any coupling sends its successful
      mass through this network, and a maximum flow can be completed
      to a coupling by pairing the remaining masses arbitrarily.

      We first analyse how much larger $\Gamma F$ is than $F$ under
      the uniform distribution. Choose a maximiser $F$ in
      \eqref{eq:defect} and add all left letters whose supports contain
      a support already selected. This leaves $\Gamma F$ unchanged and
      cannot decrease $P(F)$. Let $A$ be the vertices whose singletons
      are selected, and let $\mathcal E$ consist of the selected
      two-element supports disjoint from $A$. Now $F$ consists of
      precisely the letters whose support meets $A$ or belongs to
      $\mathcal E$. The same description holds for $\Gamma F$ with the
      next layer's supports. Since the pairs in $\mathcal E$ avoid $A$,
      $\mu(F)$ is $a_i(A)$ plus the mass of letters with support in
      $\mathcal E$, and likewise $\mu(\Gamma F)$ with $a_{i+1}(A)$.
      The mass of any given two-element support
      is nondecreasing from one layer to the next. Hence
      $\mu(\Gamma F)-\mu(F)\ge a_{i+1}(A)-a_i(A)$. With $p=p_A$ and
      $v=p(1-p)$, \eqref{eq:shift}, $u\ge w$ and the \no\ bound of
      \cref{lem:cut} therefore give
      \begin{equation}\label{eq:exp}
            \mu(\Gamma F)-\mu(F)
            \ge \frac{\lambda}{2b}u(\partial A)\ge\beta v .
      \end{equation}

      We next bound how much the two probabilities can change when
      replacing $\mu$ by $P$ and $Q$, respectively. For the fraction
      $1-r$ of the letters with $j\ne1$, membership in either set
      only depends on whether the first component lies in $A$.
      Thus, both uniform probabilities lie in $[(1-r)p,(1-r)p+r]$
      and differ from $p$ by at most $r$. Since $a\mapsto a(1-a)$
      is $1$-Lipschitz on $[0,1]$, the corresponding Bernoulli
      variances are at most $v+r$.

      The dependence on $v$ is important. It allows us to use the
      increase of $\beta v$ in \eqref{eq:exp} to offset part of the
      change in the probabilities. More precisely, for an event $B$
      with $\mu(B)=a$ we use the estimate
      \begin{equation}\label{eq:hell}
            |P(B)-a|\le D_P+2\sqrt{a(1-a)D_P}.
      \end{equation}
      To see it, put $\zeta_\omega=\sqrt{P(\omega)}-\sqrt{\mu(\omega)}$.
      The inequality $-\log x\ge1-x$ applied to
      $\sqrt{\mu(\omega)/P(\omega)}$ on the support of $P$ yields
      $\sum_\omega \zeta_\omega^2\le D_P$.
      Since the probabilities in both distributions sum to one, we have
      \[
            P(B)-a=\sum_\omega(\ind_B(\omega)-a)
                  \bigl(2\sqrt{\mu(\omega)}\zeta_\omega+\zeta_\omega^2\bigr).
      \]
      The terms containing $\zeta_\omega^2$ contribute at most $D_P$
      in absolute value. By Cauchy--Schwarz the remaining terms contribute
      at most $2\sqrt{a(1-a)D_P}$, since
      $\sum_\omega\mu(\omega)(\ind_B(\omega)-a)^2=a(1-a)$.

      Apply \eqref{eq:hell} to both marginals in \eqref{eq:defect} and
      subtract the gain in \eqref{eq:exp}. Since
      $\sqrt{D_P}+\sqrt{D_Q}\le\sqrt{2D}$, the failure probability is at most
      \[
            D+2\sqrt{2(v+r)D}-\beta v
            \le (1+2/\beta)D+2\sqrt{2rD},
      \]
      where $2\sqrt{2vD}-\beta v\le2D/\beta$ by maximising over $\sqrt v$.
\end{proof}

We now apply \cref{lem:coupling} to all $d$ coordinates. Notice that
the first term of the bound is linear in $D$. Its sum will therefore
be bounded independently of $d$. The second term has a factor of
$\sqrt r$, which we can make small by our choice of $R$.

\begin{lemma}\label{lem:large}
      In the \no\ case of \cref{lem:cut}, any two sets of density
      at least $1/q$ in successive layers have an arc from the earlier
      set to the later one if, for $B=2q$,
      \begin{equation}\label{eq:no-bound}
            (1+2/\beta)B+2\sqrt{2rdB}<k+1 .
      \end{equation}
\end{lemma}
\begin{proof}
      Let $X,Y$ have the uniform word distribution conditioned on the
      respective sets. Reveal the two words jointly one coordinate at a
      time. Given both prefixes, apply \cref{lem:coupling} to the two
      next-letter laws, each conditioned on its own prefix. This
      preserves each word's prescribed law.

      Let $D_j$ be the sum of the two conditional relative entropies
      in step $j$. By the chain rule for relative entropy~\cite[Section~2.5]{CT06},
      \[
            \sum_{j=1}^d\E D_j
            =\KL(\mathcal L(X)\Vert\mu^d)+\KL(\mathcal L(Y)\Vert\mu^d)
            \le 2\log q\le B .
      \]
      Indeed, for a product law conditioned on a set, the likelihood
      ratio on that set is the reciprocal of its density, so each relative
      entropy is $\log(1/\text{density})\le\log q$. The logarithm
      of this ratio is the sum of the conditional log likelihood ratios.
      Summing the estimate of \cref{lem:coupling} and using
      $\sum_j\E\sqrt{D_j}\le\sqrt{d\sum_j\E D_j}$ bounds the expected
      number of failures by the left side of \eqref{eq:no-bound}.
      Since the number of failures is integral, some pair has at most
      $k$ failures and hence is an arc.
\end{proof}

It remains to see why the two requirements on $k$ are compatible.
By \cref{lem:rank}, we should choose $k$ small compared with $L$,
say $k=\lfloor\xi L\rfloor$ for a small constant $\xi$. Dividing
the left-hand side of \eqref{eq:no-bound} by $L$ gives
\[
      \frac{B}{L}+\frac{2B}{\beta L}+2\sqrt{2rB}.
\]
Thus, for \cref{lem:large} we want $r$ small and $\beta L$ large.
On the other hand, the second term of \eqref{eq:yes-bound} is at most
$2\beta L/(h\xi)$. We can satisfy both requirements by choosing a
large constant $K$, choosing $h$ sufficiently large compared with $K$
and finally setting $L=\lceil K/\beta\rceil$. This ensures that
$K\le\beta L\le K+1$ even though $\beta$ depends on the cut instance.

\begin{proof}[Proof of \cref{lem:layers}]
      We choose the parameters so that \eqref{eq:yes-bound} and
      \eqref{eq:no-bound} hold simultaneously. Recall that $B=2q$
      and $C=400$. Before applying \cref{lem:cut}, we set
      \[
            \xi=\frac1{8Cq},\quad
            R=\left\lceil\frac{128 B}{\xi^2}\right\rceil,\quad
            K=\left\lceil\frac{12B}{\xi}\right\rceil,\quad
            h=\left\lceil\frac{16q(K+1)}{\xi}\right\rceil .
      \]
      After rounding the edge weights and computing $\beta=h/(2bRW)$,
      take
      \[
            L=\lceil K/\beta\rceil,\qquad d=L^2,\qquad
            k=\lfloor\xi L\rfloor .
      \]
      We first verify \eqref{eq:no-bound}. Since $W\ge h$, we have
      $0<\beta\le1$. Using $L\ge K/\beta$ and $r=1/R$, we obtain
      \[
            (1+2/\beta)B+2\sqrt{2rdB}
            \le 3B/\beta+\xi L/4\le \xi L/2<k+1 .
      \]
      Indeed, $3B/\beta\le\xi L/4$ by our choice of $K$, and
      $2\sqrt{2rdB}=2L\sqrt{2B/R}\le\xi L/4$ by our choice of $R$.
      Thus, \cref{lem:large} gives the desired arc in the \no\ case.

      For \eqref{eq:yes-bound}, note that $\xi L\ge\xi K\ge1$,
      $k+1>\xi L$ and
      $\beta L\le K+\beta\le K+1$. Hence,
      \[
            (2k+1)C/L+\frac{2d\beta}{h(k+1)}
            \le 3C\xi+\frac{2(K+1)}{h\xi}\le\frac1{2q}.
      \]
      Hence \cref{lem:rank} gives the required partitions.

      The factor $b=2q$ of $|\Omega|$ shows that $q$ divides $N$.
      Finally $W\le h+W_0(h)+1$. Thus $\beta$ is bounded away from
      zero by a constant depending only on $q$ and the word length
      $d$ is bounded in terms of $q$ alone. The alphabet has polynomial
      size in $n$. All words and all pairs in adjacent layers can be
      enumerated in polynomial time for fixed $q$.
\end{proof}

\addsec{Declaration of Generative AI Use}

Our use of generative AI for this work was limited to OpenAI Codex and
Astra. We used Codex to prepare the \LaTeX{} source for Hexagon and to
check the page layout and cross-references in the compiled PDF.

\end{document}